\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={Complex isolation and finiteness of Newtonian Dziobek central configurations with mass ratio at most 5/3},pdfauthor={Kefeng Liu and Yangshanshan Liu}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\title[Complex isolation for Dziobek configurations]{Complex isolation and finiteness of Newtonian Dziobek central configurations with mass ratio at most $5/3$}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}

\begin{document}
\begin{abstract}
Let $N\ge3$ and fix positive masses with $\max_i m_i/\min_i m_i\le5/3$. We prove that the Newtonian central configurations of affine dimension $N-2$ form finitely many labeled similarity classes. In the normalized Dziobek equations, each real solution with nonzero Gale vector and positive inverse distances is isolated in the complex solution set, with the common row value free to vary. Both conclusions hold up to $5/3+\delta_N$ for some $\delta_N>0$ depending on $N$.

On a putative complex curve, we count each distinct coordinate function once at a coincidence. A sign-change estimate makes the extremal quantity itself a local real parameter at its maximum on the admissible set, a contradiction.
\end{abstract}
\maketitle

\section{Introduction}

Let $q_1,\ldots,q_N$ be distinct points in a Euclidean space and let $m_1,\ldots,m_N$ be their positive masses. Write $r_{ij}=|q_i-q_j|$, $m_0=\sum_i m_i$ and $c=\sum_i m_i q_i/m_0$. With the gravitational constant set to one, the Newtonian $N$-body equations are
\[
  \ddot q_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{r_{ij}^3}.
\]
A configuration is central if these accelerations equal $-\lambda(q_i-c)$ for a common $\lambda>0$. It then generates a homothetic motion and, in the plane, a relative equilibrium. Central configurations of affine dimension exactly $N-2$ are called Dziobek central configurations. The planar four-body problem is the classical example~\cite{Dzi00}.

For which fixed choices of the masses are there only finitely many such configurations up to similarity? We keep all labels, including those of equal masses, and allow translations, positive dilations and orthogonal transformations, including reflections. We obtain a sufficient condition involving just the extreme masses.

\begin{theorem}\label{th:physical}
For every $N\ge3$ and every fixed positive mass vector $m$ with
\[
 R(m):=\frac{\max_i m_i}{\min_i m_i}\le\frac53,
\]
the Newtonian Dziobek central configurations form finitely many labeled similarity classes.
\end{theorem}

Our result concerns each mass vector in this range, including the boundary and all coincidences among the masses. We prove a stronger local statement about the complex equations. Normalize the scale by $\lambda=m_0$. Introduce a Gale vector $x$, inverse distances $u_{ij}$ and their inverses $v_{ij}$, using one pair of variables per unordered edge. Let $\mathcal V(m)$ be the complex affine algebraic set given by
\begin{equation}\label{eq:full}
 \begin{aligned}
 u_{ij}^3&=1-x_i x_j,\qquad u_{ij}v_{ij}=1 &&(i<j),\\
 B&:=\sum_i m_i x_i=0,\\
 T_i&:=\sum_{j\ne i}m_j x_j v_{ij}^2=\mu &&(1\le i\le N).
 \end{aligned}
\end{equation}
The row value $\mu$ is a variable. Call a real point \emph{admissible} if $x\ne0$ and all $u_{ij}>0$. Write $\mathcal S(m)$ for the set of admissible points. We impose no additional Euclidean realization condition on $\mathcal S(m)$.

\begin{theorem}\label{th:complex}
For each $N\ge3$ there exists $\delta_N>0$ such that, if $R(m)\le 5/3+\delta_N$, every point of $\mathcal S(m)$ is isolated in $\mathcal V(m)$. Consequently $\mathcal S(m)$ is finite and Theorem~\ref{th:physical} holds throughout this enlarged range.
\end{theorem}

Isolation here is set-theoretic. We allow singular points and make no assertion about components disjoint from $\mathcal S(m)$. We give no numerical value for $\delta_N$. Even at a real point with $\mu=0$, a complex curve on which $\mu$ varies has to be excluded. Real finiteness alone would leave open, for example, two conjugate branches meeting at a single real point.

\subsection*{Related results}
Moeckel~\cite[\S6, Thm.~3]{Moe01} proved finiteness for masses outside a proper algebraic subset of projective mass space. For homogeneous potentials see also Dias~\cite[Thm.~5.11]{Dia26}. Such results leave individual masses in the exceptional set to be examined. For $N=4$ Hampton and Moeckel~\cite[Thm.~1]{HM06} proved finiteness for all positive masses. For $N=5$ the corresponding dimension is three, and finiteness for positive masses is stated in~\cite[Thm.~1.1]{LL26}.

For any $N$, the two-mass theorem of~\cite[Thm.~1]{LL27} gives real finiteness for at most two distinct masses with arbitrary ratio and multiplicities. For the noncospherical branch, \cite[Corollary~22]{LL27} gives real finiteness under the ordered mass condition~\eqref{eq:ordered}, which holds strictly throughout our explicit range. Theorem~\ref{th:complex} allows all $N$ masses to be distinct and establishes complex isolation even in the overlapping range. For example, the masses $m_i=1+2(i-1)/(3(N-1))$ meet the endpoint of Theorem~\ref{th:physical}. We use the finite-coordinate pole estimate in~\cite[Lemma~36]{LL27}, whose hypotheses allow more than two mass values. We check those hypotheses starting from just one admissible point of a complex curve. The argument for curves with $\mu$ identically zero uses all the coordinate functions, without a bound on the number of their distinct values.

\subsection*{Outline of the proof}
On the locus $\mu=0$, several Gale coordinates may agree at a point and separate along a complex curve. We first group the functions that agree identically. Analytic division then gives equations that retain the multiplicities of the remaining coincidences. Their linearizations express all velocities in terms of one function whose zeros are controlled by the sign changes of the velocities.

Two choices of a real extremum complete the argument. If every admissible point of the curve has $|x_i|\le1$, we use a coordinate of greatest individual mass among those retained, or the signed difference of two such coordinates. Otherwise we maximize the absolute value of a coordinate. In either case we prove that the extremal quantity is a local parameter. The resulting real arc lies on the original complex curve, even though no real arc was assumed at the outset. The real estimates in Sections~\ref{sec:small} and~\ref{sec:large} each require a finite check of exact rational Bernstein coefficients, given in Sections~\ref{sec:coeff} and~\ref{sec:last}.

\section{The normalized system and its complex curves}\label{sec:curve}

\subsection{From a configuration to the rows}
We recall the reduction, including the sign convention for $x$ (see~\cite[\S7, Props.~8, 9 and~14]{Alb03} and~\cite[Prop.~6]{LL27}). A dilation by $d>0$ replaces $\lambda$ by $d^{-3}\lambda$, so $\lambda=m_0$ fixes the scale. The matrix with columns $(1,q_i^T)^T$ has rank $N-1$. Let $\Delta$ span its kernel. The symmetric matrix with off-diagonal entries $m_i m_j(r_{ij}^{-3}-1)$ and zero row sums annihilates the rows of the augmented position matrix by centrality. It therefore has the form $\gamma\Delta\Delta^T$. If $\gamma\ge0$, then for each pair $\Delta_i\Delta_j r_{ij}^2\le\Delta_i\Delta_j$, contradicting
\[
  \sum_{i<j}\Delta_i\Delta_j r_{ij}^2=0,\qquad
  \sum_{i<j}\Delta_i\Delta_j=-\tfrac12\sum_i\Delta_i^2<0.
\]
The first identity follows by expanding the distances and using the affine dependence. Thus $x_i=\sqrt{-\gamma}\,\Delta_i/m_i$ gives \eqref{eq:full} with $u_{ij}=1/r_{ij}$ and $v_{ij}=r_{ij}$. Indeed,
\[
 T_i=\sum_j m_j x_j |q_j|^2
\]
is independent of $i$. It vanishes precisely when $(|q_j|^2)_j$ belongs to the row space of the augmented matrix, equivalently when the points lie on a sphere. The distances determine the Gram matrix based at $q_N$ by polarization. Finiteness of $\mathcal S(m)$ therefore suffices for geometric finiteness.

\subsection{Reduction to a curve with zero row value}
A nonisolated point of a complex affine algebraic set lies on a positive-dimensional irreducible component. Intersect with a hyperplane through the point that does not contain this component. Each component of the intersection has codimension one by the principal ideal theorem, since the defining linear form is nonzero in the coordinate domain. Repeating this step on a component through the point gives a closed irreducible curve.

Normalize the projective closure of this curve. The normalization is finite by finiteness of integral closure for affine algebras over a field, and surjective by lying over. The resulting nonsingular projective model~\cite[Ch.~I, \S6, Cor.~6.11--6.12]{Har77} is a connected compact Riemann surface on analytification~\cite[Appendix~B, \S1]{Har77}. Its coordinate functions are meromorphic and are holomorphic at every point over the affine curve.

\begin{proposition}\label{prop:mu}
Let $\ell,s,M$ be the smallest, second smallest and largest masses, counted with repetitions. Suppose
\begin{equation}\label{eq:ordered}
 2\bigl(\ell s+M(\ell+s)\bigr)\ge (2^{1/3}-1)(\ell+s+M)^2 .
\end{equation}
Every irreducible algebraic curve in $\mathcal V(m)$ containing an admissible point has $\mu\equiv0$. In particular this holds if $R(m)\le5/3$.
\end{proposition}

\begin{proof}
Put $D_{ij}=v_{ij}^2$. For arbitrary constants $\eta_i$ the row equations give
\begin{equation}\label{eq:cancel}
 \mu\sum_i\eta_i m_i x_i
   =\sum_{i<j}(\eta_i+\eta_j)m_i m_j(D_{ij}-u_{ij}),
\end{equation}
since $x_i x_jD_{ij}=D_{ij}-u_{ij}$. Take all weights equal to one. Balance and differentiation of the cube equations on the projective model give
\[
  U:=\sum_{i<j}m_i m_j u_{ij}=\sum_{i<j}m_i m_j D_{ij},
  \qquad 3\,dU=-\sum_i m_i T_i\,dx_i=-\mu\,dB=0.
\]
These identities also occur in~\cite[Lemma~2.1]{LL26} and~\cite[\S3]{LL27}. Here all edge variables belong to the curve's function field from the start. At the given admissible point, writing $W=\sum_{i<j}m_i m_j$, we get
\begin{equation}\label{eq:excess}
 3(U-W)=\sum_{i<j}m_i m_j\frac{(u_{ij}-1)^2(2u_{ij}+1)}{u_{ij}^2}>0 .
\end{equation}
Equality would force all pair products $x_i x_j$ to vanish, contrary to balance and $x\ne0$. Thus $U$ is a real constant greater than $W$ on the whole curve.

Some $x_i$ is nonconstant, since the remaining variables take only finitely many values when $x$ is fixed. At a pole of a Gale coordinate let $d$ be the largest pole order among the $x_i$, and choose a nonzero leading coefficient $a$ of order $d$ in a local parameter $z$. In \eqref{eq:cancel} take $\eta_i=1$ if $z^d x_i\to a$, $\eta_i=-1$ if $z^{-d}x_i\to1/a$, and zero otherwise. A pair with nonzero coefficient cannot have $x_i x_j\to1$. Hence its $D_{ij}$ stays bounded, and $u_{ij}=O(|z|^{-2d/3})$. The coefficient of $\mu$ has exact pole order $d$ by positivity of the masses. It follows that $\mu\to0$, as in~\cite[Lemma~20]{LL27}. A constant $\mu$ must therefore vanish.

If $\mu$ is nonconstant it has a pole where all $x_i$ are finite. Put $a_i=x_i(P)$ there. Each row needs a partner $j\ne i$ with $a_i a_j=1$, so no $a_i$ is zero. For $a\ne\pm1$ occurring among the limits, take opposite weights on the groups with limits $a$ and $1/a$, and zero elsewhere. The right side of \eqref{eq:cancel} stays bounded. Thus
\[
 a^2 \sum_{a_i=a}m_i=\sum_{a_i=1/a}m_i,
\]
and the limits are real. If exactly two labels have the same unit limit, opposite weights on them likewise give equality of their masses. Put $\tau_i=m_i|a_i|$. The two halves of each nonunit reciprocal group have equal total weight, since $|a|\sum_{a_i=a}m_i=|a|^{-1}\sum_{a_i=1/a}m_i$. Balance at $P$ gives
\[
 \sum_{a_i>0}\tau_i=\sum_{a_i<0}\tau_i>0 .
\]
Scaling all masses by the same factor makes both sums one and preserves \eqref{eq:ordered} and the sign of $U-W$. The limiting edge variables are actual cube roots of $1-a_i a_j$.

The finite-coordinate pole lemma~\cite[Appendix~E, Lemma~36]{LL27} excludes a pole with these reciprocal relations, the strict potential excess \eqref{eq:excess} and the ordered mass condition \eqref{eq:ordered}. The estimate uses the real part of the limiting potential and allows every possible cube-root phase. Only this pole estimate is needed. The real finiteness conclusion of \cite[Corollary~22]{LL27} alone would not exclude a complex branch through a single admissible point. This excludes the nonconstant case even when $\mu$ vanishes at the original point.

Finally, if $R(m)\le5/3$, divide the masses by $\ell$. The left side of \eqref{eq:ordered} is at least $6$ and the right side is at most $(13/50)(1+2\cdot5/3)^2<6$.
\end{proof}

\subsection{Compactness}
\begin{lemma}\label{lem:compact}
For $m$ in a compact subset of the positive mass cone, the pairs $(m,P)$ with $P\in\mathcal S(m)$ form a compact set.
\end{lemma}

\begin{proof}
Suppose along a sequence that $a=\max_i|x_i|\to\infty$. Pass to a subsequence with convergent masses and fixed extreme labels. Reversing $x$ and $\mu$ together, let $a$ be the positive extreme and $-b$ the negative one. Balance implies $b$ is comparable to $a$. Since $x_i x_j<1$ for distinct labels, every other entry is $O(1/a)$. Denote the endpoint masses by $m_a,m_{-b}$. Then $m_a-m_{-b}b/a=O(a^{-2})$.

The weighted cancellation argument above also gives $\mu/a\to0$ along a subsequence. Indeed, take limits in the Riemann sphere of all $x_i/a$ and $ax_i$. Use opposite weights on the labels with $x_i/a\to1$ and those with $ax_i\to1$. The coefficient of $\mu$ divided by $a$ tends to a positive number and the right side of \eqref{eq:cancel} is $O(a^{2/3})$.

Write $g(z)=(1-z)^{-2/3}$ for $z<1$. For every other label $j$, divide its row by $a$ to get
\[
 m_a g(ax_j)-m_{-b}(b/a) g(-bx_j)=o(1).
\]
One of the two $g$-values is at most one. Both are therefore bounded, and their difference tends to zero. As their arguments have opposite weak signs, both values tend to one. Thus $ax_j,bx_j\to0$. All squared distances stay bounded, whereas the inverse distance $(1+ab)^{1/3}$ diverges. This contradicts the pointwise equality of the two sums defining $U$.

With $x$ bounded the $u_{ij}$ are bounded, and the same equality bounds all $v_{ij}$ by positivity. Thus $u_{ij}$ stay away from zero and $\mu$ is bounded. Finally, if $a\to0$, balance gives $\mu=-m_i x_i+O(a^3)$ for every $i$ by expansion of $g$. Summing gives $\mu=O(a^3)$, hence $a=O(a^3)$, impossible since $a>0$. All limit points are admissible.
\end{proof}

\section{Equations at coincident coordinates}\label{sec:merge}

Fix a closed irreducible complex algebraic curve $C\subset\mathcal V(m)$ with $\mu\equiv0$ and $K_C:=C\cap\mathcal S(m)\ne\varnothing$. We shall prove the following restriction without any initial hypothesis on the masses.

\begin{proposition}\label{prop:extreme}
The maximum of $|x_i|$ over $K_C$ and all labels is greater than one. At any point attaining this maximum, orient the coordinates so that a maximizing entry is positive. Denote this entry by $a$, the most negative entry by $-b$, and the second largest positive entry by $r$, counting labels. Then the corresponding individual masses satisfy
\begin{equation}\label{eq:necessary}
 m_r>\tfrac53\min\{m_a,m_{-b}\}.
\end{equation}
\end{proposition}

The maximum exists by Lemma~\ref{lem:compact}. The orientation change, if needed, maps the entire curve isomorphically to its image. The labels in \eqref{eq:necessary} are selected only at the extremum.

The proposition gives the same restriction for every positive-dimensional irreducible closed algebraic subset of $\mathcal V(m)\cap\{\mu=0\}$ that contains an admissible point. Indeed, maximize the modulus on its compact admissible part and take an irreducible curve inside that subset through the maximizing point. The same maximum is attained on the curve. This argument preserves any additional polynomial conditions defining the subset.

\subsection{A function of one real variable}
At any $P\in K_C$ write $\xi_i=x_i(P)$. Both signs occur by balance, and each occurs at least twice, since the row of the only label on one side would have a strict sign. Set
\[
 k=\tfrac23,\quad g(z)=(1-z)^{-k},\quad
 Q(z)=\frac{g(z)-1}{z},\quad Q(0)=k,\quad
 f(z)=g(z)+zg'(z).
\]
The functions are real analytic for $z<1$ and $Q$ has positive derivatives of every order there, by $Q(z)=\int_0^1g'(\lambda z)\,d\lambda$. Subtracting balance from the row at a nonzero entry and dividing by that entry gives
\begin{equation}\label{eq:single}
 m_i=\sum_{j\ne i}w_j Q(\xi_i\xi_j),\qquad w_j=m_j\xi_j^2 .
\end{equation}
For two distinct labels of the same sign, retain the mutual term in each row and multiply. The other terms include strictly positive ones. Thus $(g(\xi_i\xi_j)-1)^2<1$, or
\begin{equation}\label{eq:pair}
 0<\xi_i\xi_j<\kappa:=1-2^{-3/2}<0.648.
\end{equation}
We use finite decimals as exact rationals throughout.

For $|t|<1$ and $t\xi_j<1$ for all $j$, define
\begin{equation}\label{eq:F}
 S_*(t)=\sum_j w_j Q(t\xi_j),\qquad F_*(t)=S_*(t)/g(t^2).
\end{equation}
At each nonzero entry $\xi_i$ in this domain, adding its own term back to \eqref{eq:single} yields $F_*(\xi_i)=m_i$. Balance identifies the function in \cite[Appendix~A, (A.9)]{LL27} as
\[
 E_\rho(t)=\sum_j m_j\xi_j g(t\xi_j)-\rho t g(t^2)
          =t g(t^2)(F_*(t)-\rho).
\]
We need the multiplicity of a zero of $F_*-\rho$ even at $t=0$, where $E_\rho$ already contains a factor $t$.

Two real estimates will be used. Both refer to the original labels. Their proofs occupy Sections~\ref{sec:small} and~\ref{sec:large}.

\begin{lemma}[Unit range]\label{lem:unit}
Suppose all $|\xi_i|\le1$. Then $F_*''(t)<0$ on $[-0.81,0.81]$. On each side of zero there is at most one label with $|\xi_i|>0.81$. Its mass is strictly smaller than that of a label with the second largest modulus on the same side.
\end{lemma}

\begin{lemma}[Large coordinate]\label{lem:large}
Use the notation $a,-b,r$ of Proposition~\ref{prop:extreme} at any admissible point with $\mu=0$ oriented so that $a=\max_i|\xi_i|>1$. If $m_r\le(5/3)\min\{m_a,m_{-b}\}$, then $ab<0.9$ and $F_*'(t)>0$ on $[-b,r]$.
\end{lemma}

\subsection{Classes of identical coordinate functions}
Discard only the labels whose coordinates are identically zero on $C$. Group the remaining labels by equality of their coordinate functions on $C$. Denote the distinct functions by $X_1,\ldots,X_d$, their values at $P$ by $c_j$, and their independent local variables by $z_j$. Distinct functions can have the same value at $P$, and some may vanish there. On the smooth projective model the zeros of each $X_i$ and of each $X_i-X_j$ for $i\ne j$ are isolated. Thus this fixed grouping works near every preimage of $P$.

Locally the cube equations determine the edges holomorphically, using the branches positive at $P$. In particular, two labels with the same coordinate function have identical edges to every third label. Subtraction of their rows gives equality of their individual masses since the coordinate function is not identically zero. Write $\rho_i$ for the individual mass in class $i$, $n_i$ for its size and $M_i=n_i\rho_i$ for its total mass.

Near $c=(c_1,\ldots,c_d)$ the balance and row equations give real analytic equations in the independent class variables, with holomorphic extensions given by
\begin{equation}\label{eq:class}
 \begin{aligned}
 \sum_j M_j z_j&=0,\\
 R_i(z)&:=\sum_{j\ne i}M_j z_j^2 Q(z_i z_j)
          +(M_i-\rho_i)z_i^2 Q(z_i^2)-\rho_i=0 .
 \end{aligned}
\end{equation}
For $n_i=1$ omit the entire term involving $Q(z_i^2)$, even if $|c_i|\ge1$. For $n_i>1$ the term is regular by the edge equation. The original row minus balance is $z_iR_i(z)$. Hence \eqref{eq:class} holds on the curve near $P$ by continuation from $X_i\ne0$. This keeps the equation $R_i=0$ even at $c_i=0$. Conversely, these equations restore every zero row, including those of discarded labels, whose incident edges are one.

Put
\[
 S(t;z)=\sum_jM_j z_j^2 Q(tz_j),\qquad F(t;z)=S(t;z)/g(t^2)
\]
on the domain of \eqref{eq:F} and locally in its complex neighborhood. Then $F(t;c)=F_*(t)$. Call $i$ an interior class if $c_i$ lies in the interval of Lemma~\ref{lem:unit} or Lemma~\ref{lem:large}, whichever is being applied. In the latter case $b<1$ and $ar<\kappa$ by \eqref{eq:pair}, so the interval lies in the required domain. For interior classes,
\begin{equation}\label{eq:target}
 R_i(z)=g(z_i^2)\bigl(F(z_i;z)-\rho_i\bigr).
\end{equation}
In this identity the sum uses the total class mass and the restored diagonal uses one individual mass.

\subsection{Division before restriction}
Fix an interior value $y$, let $I_y=\{i:c_i=y\}$ and let $l=|I_y|$. By \eqref{eq:target} all these classes have individual mass $\rho=F_*(y)$. In the independent variables near $(y,c)$ analytic division gives
\begin{equation}\label{eq:division}
 \begin{aligned}
 P_y(t;z)&=\prod_{i\in I_y}(t-z_i),\\
 F(t;z)-\rho&=P_y(t;z)A_y(t;z)+L_y(t;z),\qquad \deg_t L_y<l.
 \end{aligned}
\end{equation}
For clarity, choose a small circle $\Gamma$ about $y$ enclosing the nodes for all nearby $z$. For $t$ inside $\Gamma$ set
\[
 A_y(t;z)=\frac{1}{2\pi\mathrm i}\int_\Gamma
           \frac{F(w;z)-\rho}{P_y(w;z)(w-t)}\,dw.
\]
By Cauchy's formula, the integral for $L_y$ has the same integrand multiplied by $P_y(w;z)-P_y(t;z)$. The difference cancels $w-t$ and gives a polynomial of degree less than $l$ in $t$. All coefficients are holomorphic and real for real parameters by uniqueness. On the curve the remainder vanishes at all $l$ nodes, which are distinct off isolated points. Its coefficients therefore vanish identically along the local curve. In particular $F_*(t)-\rho$ has a zero of order at least $l$ at $y$.

Adjoin these remainder coefficients as equations to \eqref{eq:class} for every interior value. Call the resulting equations the auxiliary system at $P$. We differentiate the full identity \eqref{eq:division} in the ambient class variables. The derivative of the remainder vanishes in the kernel of this system.

Let $h$ be a real vector in that kernel. Differentiation at fixed $t$ gives
\begin{equation}\label{eq:velocity}
 U_h(t):=\dot S(t;c)=\frac1t\sum_j M_j h_j f(tc_j),
 \qquad U_h(0)=\tfrac43\sum_j M_j c_j h_j .
\end{equation}
Indeed, $t\,\partial_z[z^2 Q(tz)]=f(tz)-1$, and $\sum_j M_j h_j=0$. Equation~\eqref{eq:target} gives
\begin{equation}\label{eq:move}
 U_h(c_i)=-g(c_i^2) F_*'(c_i)h_i
\end{equation}
for each interior class. If $h_i=h_y$ on $I_y$, then $\dot P_y=-h_y P_y'$, where primes are $t$-derivatives. Combining the two derivatives of \eqref{eq:division} yields
\begin{equation}\label{eq:confluent}
 U_h(t)/g(t^2)+h_y F_*'(t)
     =(t-y)^l(\dot A_y(t;c)+h_y A_y'(t;c)).
\end{equation}
The equality of the velocities will be imposed as a linear condition when needed. We do not assume it on the original curve.

\begin{lemma}[Local parameter]\label{lem:parameter}
Let $\Phi$ be a real linear function of the class variables. If the real kernel of the auxiliary system at $P$ intersects $\ker d\Phi$ only in zero, then $\Phi$ takes values on both sides of $\Phi(c)$ on $K_C$ arbitrarily near $P$.
\end{lemma}

\begin{proof}
The derivative matrix is real and has the same rank over $\mathbb C$. Its kernel cannot be zero, since then the implicit function theorem would isolate $c$, whereas a branch of $C$ through $P$ gives distinct class vectors tending to $c$. The latter follows from local recovery of all edges and $\mu=0$. Thus the rank is $d-1$. Take $d-1$ independent equations and use $\Phi$ as last coordinate. Their common zero set near $c$ is a holomorphic graph over $\Phi$, real for real parameters.

Restore all labels and edges on this graph and put $\mu=0$. The distinct points of the branch on the graph have distinct $\Phi$-parameters, since each parameter determines a unique graph point. Every polynomial defining $C$ therefore restricts to a holomorphic function of one variable with zeros accumulating at $\Phi(c)$. By the identity theorem the restored graph lies on $C$ itself. The real segment has positive edges and nonzero Gale vector after shrinking. Both halves therefore lie in $K_C$. This proves the assertion without assuming that $C$ is invariant under conjugation.
\end{proof}

\section{Sign changes and extrema}\label{sec:extrema}

\subsection{A zero bound for the variation}
We use \eqref{eq:velocity} on intervals where the summands with nonzero coefficients are regular. This may extend its original domain.

\begin{lemma}\label{lem:variation}
Let $y_1<\cdots<y_n$ be real and let $J$ be a compact interval containing zero. For every $t\in J$ assume $ty_j<1$ for all $j$ and $ty_j<-1$ for at most one $j$. Suppose the real coefficients $d_j$ are nonzero, $\sum_j d_j=0$, and the sequence of coefficients changes sign $v$ times. Then the function
\[
 t^{-1}\sum_j d_j f(ty_j)
\]
extended through zero has at most $v-1$ zeros on $J$, counted with multiplicity.
\end{lemma}

\begin{proof}
We first prove strict positivity of the Wronskian of any $l$ columns $f(ty_j)$ in increasing source order. Relabel the chosen sources $y_1,\ldots,y_l$. Set $z_j=ty_j$ and $b_j=y_j/(1-z_j)$, so $b_1<\cdots<b_l$. With $(k)_i$ the rising factorial, differentiation of $f(ty)=\partial_y(yg(ty))$ gives
\[
 \partial_t^i f(ty_j)=(k)_i(1-z_j)^{-k}
       \bigl((i+1)b_j^i+(i+k)t b_j^{i+1}\bigr),\qquad 0\le i<l.
\]
Remove the positive column factors $(1-z_j)^{-k}$ and row factors $(k)_i(i+1)$. Divide the determinant by $\prod_{p<q}(b_q-b_p)$ and multiply by $\prod_j(1-z_j)$. The result is
\begin{equation}\label{eq:wronskian}
 \frac{(k)_l}{l!}
 \left[1+(1-k)\int_0^1 w^{k-2}
       \left(1-\prod_{j=1}^l(1-w+wz_j)\right)dw\right].
\end{equation}
To see this, expand by rows. Only a final segment of rows can take the higher power, since otherwise two exponents agree. For $p$ such rows the determinant of the resulting powers divided by the Vandermonde is the elementary symmetric polynomial $e_p(b)$, by expansion of the Vandermonde with one extra variable. Thus before the final multiplication we have
\[
 \sum_{p=0}^l \frac{(k+l-p)_p}{(l-p+1)_p}\,
    e_p\left(\frac{z_1}{1-z_1},\ldots,\frac{z_l}{1-z_l}\right).
\]
After clearing the denominators, both expressions are affine in each variable. We may now evaluate the polynomials at the vertices of $[0,1]^l$. With $m$ zeros and $l-m$ ones the multiplied sum equals $(k+m)_{l-m}/(m+1)_{l-m}$. For $m>0$, integration by parts gives the bracket in \eqref{eq:wronskian} as
\[
 1+(1-k)\int_0^1 w^{k-2}\bigl(1-(1-w)^m\bigr)\,dw
 =m\int_0^1w^{k-1}(1-w)^{m-1}\,dw=\frac{m!}{(k)_m}.
\]
For $m=0$ the bracket is one. This proves the identity.

For $z_j\in[-1,1)$ the bracket is at least one. If one $z_j<-1$, the partial derivative of the bracket with respect to this argument is strictly negative. Indeed, in the integral of $w^{k-1}$ times the product of the other factors, pair $w$ and $1-w$. For $0<w<1/2$ and $-1\le z<1$ we have
\[
 1-w+wz\ge |w+(1-w)z|,\qquad w^{k-1}>(1-w)^{k-1}.
\]
Thus the integral is positive, and decreasing the exceptional argument below $-1$ increases the bracket.

Group the consecutive terms of each sign into one column with positive coefficients $|d_j|$. By multilinearity each initial Wronskian of these $v+1$ columns is strictly positive. A nonzero linear combination has at most $v$ zeros, counting multiplicities. Indeed, divide by the first column and differentiate. Each initial Wronskian of the derived columns is the next original Wronskian divided by a positive power of the first column. Induction and Rolle's theorem now give the bound, including at endpoints. Finally $\sum_j d_j f(0)=0$. Division by $t$ removes one zero, even when the quotient still vanishes there.
\end{proof}

\subsection{When every coordinate has modulus at most one}
Assume first that $|x_i|\le1$ throughout $K_C$. We use Lemma~\ref{lem:unit} and the auxiliary system at any point of $K_C$. The greatest individual mass $\rho_*=\max_{1\le i\le d}\rho_i$ among the retained classes is independent of the point. Every class of mass $\rho_*$ is interior, since a label outside the interval has a heavier label of the same sign. A retained class whose value happens to be zero is included when taking this maximum.

By \eqref{eq:division} the number of classes of mass $\rho_*$ is at most two. Indeed, $F_*-\rho_*$ is strictly concave with strictly negative second derivative and the classes count as roots with multiplicity. Any coincidence of two distinct classes must be interior by \eqref{eq:pair}, and forces $F_*'=0$ there. It occurs at the unique maximum of $F_*$ on the interval and hence involves precisely two classes of greatest mass.

To apply Lemma~\ref{lem:parameter}, take
\[
 \Phi(z)=
 \begin{cases}
 z_p &\text{if only class }p\text{ has mass }\rho_*,\\
 z_p-z_q &\text{if classes }p,q\text{ have mass }\rho_* .
 \end{cases}
\]
Fix the order of $p,q$ once on $C$. We maximize this same $\Phi$ on $K_C$ throughout. Suppose $h\ne0$ belongs to the auxiliary kernel with $d\Phi(h)=0$. At any coincidence the two velocities agree. Combine their coefficients in \eqref{eq:velocity} by adding their total masses. Order the distinct positions increasingly and delete zero velocities. The remaining list is nonempty. Its number $v$ of sign changes is at least one by differentiated balance and positive weights.

For an exterior position $c_j$ with $h_j\ne0$, use a test point close to $1/c_j$ on the side where $tc_j<1$. There $U_h$ has sign $\operatorname{sgn}(c_jh_j)$, because $f(tc_j)\to+\infty$ and every other term stays bounded. These test points lie outside the interior interval in the original order, also when $c_j=\pm1$. On the convex hull of the interval and the test points, all moving sources satisfy $tc_j<1$ and $|t|<1/0.81$. Two sources with $tc_j<-1$ would have the same sign and product greater than $0.81^2>\kappa$. Lemma~\ref{lem:variation} therefore bounds the number of zeros of $U_h$ by $v-1$.

\smallskip
\noindent\emph{One class of greatest mass.} Here $h_p=0$, so $U_h(c_p)=0$. At each interior class to the left of $c_p$, strict concavity and comparison with the chord to $c_p$ give $F_*'>0$. To the right $F_*'<0$. By \eqref{eq:move}, $U_h$ has sign opposite to the velocity on the left and the same sign on the right. The exterior tests give exactly these signs. If the two sublists have $v_L,v_R$ sign changes, we obtain at least $v_L+v_R+1\ge v$ zeros, including the one at $c_p$.

\smallskip
\noindent\emph{Two classes at distinct positions.} For the local sign count only, call the left position $c_p$ and the right position $c_q$. Interchanging the names changes at most the sign of the difference, leaving the constraint $d\Phi(h)=0$, or $h_p=h_q$, unchanged. No class lies strictly between them, since there $F_*>\rho_*$. The derivatives at $c_p,c_q$ are respectively positive and negative, with the same strict signs farther to the left and right. If the two velocities vanish we have two distinct intervening zeros. Otherwise include $p$ on the left and $q$ on the right. There is no sign change between them. The two sublists alone give $v$ zeros.

\smallskip
\noindent\emph{Two classes at the same position.} Write $c_p=c_q=y$ and $h_p=h_q=h_y$. Since $F_*'(y)=0$, \eqref{eq:confluent} gives
\[
 U_h(y)=0,\qquad U_h'(y)=-g(y^2) F_*''(y) h_y .
\]
When $h_y=0$ the intervening zero suffices as in the first case. Otherwise $U_h$ has sign opposite to $h_y$ just to the left of $y$ and the same sign just to the right. Append this common velocity to the left list and prepend it to the right one. The two lists account for all $v$ sign changes, and the signs on the two sides give the corresponding zeros away from $y$. The central zero is additional. This also works for $y=0$, since only the explicit factor $t$ was removed in Lemma~\ref{lem:variation}.

In all three cases we contradict the upper bound. Thus Lemma~\ref{lem:parameter} applies wherever $\Phi$ attains its maximum on the nonempty compact set $K_C$. The resulting contradiction rules out the unit range for the entire curve.

\subsection{The largest modulus}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:extreme}]
Take any point of $K_C$ attaining the largest modulus. We have just shown that this modulus $a$ exceeds one. After orientation the positive extreme is unique by \eqref{eq:pair}. Suppose \eqref{eq:necessary} fails. Lemma~\ref{lem:large} gives $ab<0.9$ and $F_*'>0$ on $[-b,r]$, which contains all remaining entries. Thus no distinct classes coincide, by \eqref{eq:division}.

Take $\Phi$ to be the coordinate of the class at $a$. In the kernel with $d\Phi(h)=0$ this class is stationary. If $h\ne0$, every moving source lies in $[-b,r]\subset(-1,1)$. At each such position \eqref{eq:move} makes $U_h$ opposite in sign to the velocity. Hence $v$ sign changes give at least $v$ zeros in this interval, contrary to Lemma~\ref{lem:variation}. Lemma~\ref{lem:parameter} would now allow a larger value of $\Phi$ on the same curve. This proves \eqref{eq:necessary}.
\end{proof}

\subsection{Isolation and stability}
\begin{proof}[Proof of Theorems~\ref{th:physical} and~\ref{th:complex}]
First assume $R(m)\le5/3$. A nonisolated admissible point would lie on a closed irreducible complex curve in $\mathcal V(m)$. Proposition~\ref{prop:mu} puts the whole curve in $\mu=0$. Proposition~\ref{prop:extreme} then contradicts the mass ratio. Every admissible point is consequently an isolated complex point, hence a zero-dimensional irreducible component. There are only finitely many components. The reduction in Section~\ref{sec:curve} proves Theorem~\ref{th:physical}.

For the strict margin, rescale the masses so that the minimum is one. This changes only $\mu$ by the same factor in \eqref{eq:full}. If no such margin exists, choose mass vectors $m^{(j)}$ with $R(m^{(j)})\le 5/3+1/j$ and admissible points $P_j$ nonisolated in the respective complex sets. By Lemma~\ref{lem:compact} take a subsequence converging to $(m,P)$ with $P\in\mathcal S(m)$ and $R(m)\le5/3$. Choose a small closed complex ball centered at $P$ meeting $\mathcal V(m)$ only in $P$.

For large $j$ an irreducible affine curve through $P_j$ must meet the boundary sphere. Indeed, on its connected projective model delete the finitely many points over infinity. The remainder is path connected and some affine coordinate is unbounded there, since a nonconstant coordinate has a pole. A path from a preimage of $P_j$ to a point outside the ball crosses the sphere. By compactness a subsequence of these crossing points converges to a solution of \eqref{eq:full} for $m$ on the sphere, a contradiction. This proves Theorem~\ref{th:complex}.
\end{proof}

It remains to prove the two real estimates, Lemmas~\ref{lem:unit} and~\ref{lem:large}.

\section{Curvature in the unit range}\label{sec:small}

Here and in Section~\ref{sec:large} we work at a single admissible point with $\mu=0$, with the original labels and weights of \eqref{eq:single}. Zero entries contribute zero weight. The estimates do not require a curve.

\subsection{The outer labels}
Put $v=(1-z)^{1/3}$ for $z<1$. We shall use
\begin{equation}\label{eq:Qbounds}
 Q(z)=\frac{1+v}{v^2(1+v+v^2)},\qquad
 (1-z)Q(z)=1-\frac1{1+v+v^2},\qquad
 Q(z)\ge\frac4{6-5z}.
\end{equation}
The middle expression decreases strictly with $z$. For the inequality, clearing denominators gives the nonnegative numerator $(1-v)^2(v^2+3v+1)$.

If the greatest modulus $p$ on one side exceeds $0.81$, it occurs only once by \eqref{eq:pair}. Reverse signs if necessary so that $p>0$, and let $u>0$ be the second largest entry on that side. We give the comparison of~\cite[Lemma~26]{LL27} in the form needed here. For every other positive entry $y\le u$,
\[
 Q(py)-Q(uy)<\frac{(p-u)y}{1-uy}Q(py)
 \le\frac{(p-u)u}{1-u^2}Q(py).
\]
For negative $y$ the difference is negative. Subtracting the rows \eqref{eq:single} at $p,u$ with the mutual terms kept separate therefore gives, with $z=pu$,
\[
 m_p[1-z+(p^2-z^2)Q(z)]
  <m_u[1-u^2+u^2(1-z)Q(z)] .
\]
In fact the sum of the remaining differences is bounded above by $(p-u)u(m_p-m_u u^2 Q(z))/(1-u^2)$. The first bracket exceeds the second by
\[
 (p-u)\bigl[(p(1-u^2)+u)Q(z)-u\bigr]>0,
\]
since $u^2<z<\kappa$ and $(2-u^2)Q(u^2)>1$ by \eqref{eq:Qbounds}. Thus $m_p<m_u$.

We also need a bound when two entries have modulus greater than $0.9$, say $A,-B$ with $A,B>0.9$. Then all remaining entries have modulus less than $0.67$. To prove this, put $s_i=m_i|\xi_i|$ on the nonzero labels and $d_{ij}=|g(\xi_i\xi_j)-1|$. Equation~\eqref{eq:single} gives $s_i=\sum_{j\ne i}d_{ij}s_j$. Consequently
\[
 \sum_i h_i^2-2\sum_{i<j}d_{ij}h_i h_j
   =\sum_{i<j} d_{ij}s_i s_j(h_i/s_i-h_j/s_j)^2 .
\]
The right side vanishes only for multiples of $s$. There are at least four nonzero labels, so each three-label principal minor is positive. Its three edge coefficients satisfy $d_1^2+d_2^2+d_3^2+2d_1d_2d_3<1$. A third modulus at least $0.67$ would give coefficients greater than $0.326,0.269,0.851$, respectively, using $1-g(-0.81)$, $1-g(-0.603)$ and $g(0.603)-1$. These bounds follow by cubing and give a sum greater than $1.05$, a contradiction.

\subsection{A curvature kernel}
Assume $|\xi_i|\le1$. Define
\begin{equation}\label{eq:curv}
 \begin{aligned}
 \mathcal R(t,y)
 &=(1-t^2)^{4/3}\frac{d^2}{dt^2}\bigl[(1-t^2)^{2/3}Q(ty)\bigr]\\
 &=-\tfrac49(3-t^2)Q(ty)-\tfrac83t(1-t^2)yQ'(ty)
           +(1-t^2)^2 y^2 Q''(ty).
 \end{aligned}
\end{equation}
We prove $\sum_j w_j\mathcal R(t,\xi_j)<0$ on $|t|\le0.81$.

\begin{lemma}\label{lem:endpoints}
For fixed $|t|\le0.81$ the maximum of $\mathcal R(t,y)$ on every closed subinterval of $[-1,1]$ occurs at an endpoint.
\end{lemma}

\begin{proof}
By simultaneous reflection take $t\ge0$. At $t=0$ the claim follows from the quadratic in $y$. Suppose $t>0$. For $y\ge0$, expand $Q(ty)$ in powers of $y$. All coefficients are positive, and in \eqref{eq:curv} the sign of the coefficient of $y^n$ is the sign of
\[
 n(n-1)(1-t^2)^2-\tfrac83 n t^2(1-t^2)-\tfrac49(3-t^2)t^2 .
\]
This quadratic in $n$ has precisely one positive root. Thus the derivative in $y$ can change sign only from negative to positive. Indeed, divide it by the power of $y$ in its first positive term. The negative terms then have negative exponents and the positive terms nonnegative exponents. The series and its derivatives converge on a neighborhood of $[0,1]$.

For $y\le0$ write $Q(z)$ as a positive average, up to a constant, of $(1-Yz)^{-1}$ for $0<Y<1$. In fact the substitution $s=(1-z)u$ gives
\[
 g(z)=\frac{\int_0^\infty s^{-k}(1+s-z)^{-1}\,ds}
            {\int_0^\infty s^{-k}(1+s)^{-1}\,ds}.
\]
Subtract the value at zero and divide by $z$. The new weight is proportional to $s^{-k}/(1+s)^2$, with $Y=1/(1+s)$. The weight is integrable and the denominators stay away from zero, so differentiation under the integral is valid.

For the kernel $(1-ty)^{-1}$ in place of $Q(ty)$, the derivative in $y$ of the first line of \eqref{eq:curv}, multiplied by $9(1-ty)^4/2$, is
\[
 t(9-12t^2-t^4)y^2+2(7t^4-12t^2+9)y+14t^3-18t .
\]
The linear coefficient is positive. If the quadratic coefficient is nonpositive, the polynomial is nonpositive on $[-1,0]$. Otherwise convexity reduces the check to $0$ and $-1$. At $-1$ the value is $-(1+t)^2(t^3+12t^2-27t+18)<0$. Substituting $Yy$ and averaging shows that $\mathcal R(t,y)$ is nonincreasing on $[-1,0]$. This also deals with intervals crossing zero.
\end{proof}

\subsection{Removing at most two contributions}
Write $[z]_+=\max(0,z)$ and set
\begin{equation}\label{eq:polyH}
 H(t)=(103+490t+93t^2+76t^3+56t^4)/1000 .
\end{equation}
We verify $\mathcal R(t,1)<H(t)$ in Section~\ref{sec:coeff}. For $0\le y\le1$ and $t\ge0$ the endpoint lemma gives $\mathcal R(t,y)\le H(t)$ since $\mathcal R(t,0)<0<H(t)$. For $t<0$ the monotonicity on the negative half in the preceding proof, after reflection, gives $\mathcal R(t,y)\le\mathcal R(t,1)<H(t)$ even when $H(t)<0$. The corresponding bound on $[-1,0]$ is $H(-t)$.

Call an entry exceptional in this subsection if its modulus exceeds $0.9$. With no exceptional entry it suffices to verify $\mathcal R(t,0.9)<0$ for $|t|\le0.81$, by reflection and Lemma~\ref{lem:endpoints}. If just one entry is exceptional, orient it as $A>0.9$. By \eqref{eq:pair} the remaining entries lie in $[-0.9,0.72]$. The row at $A$ gives
\[
 w_A=\sum_{j\ne A} w_j A^2 Q(A\xi_j)\le\sum_{j\ne A}w_j Q(\xi_j).
\]
Here and below a coordinate naming an exceptional label is used as a subscript. For fixed $y$, $p^2Q(py)$ is increasing for $p>0$ with $py<1$. For $y<0$ use $p(1-g(-p|y|))/|y|$, and for $y\ge0$ use positivity of $Q,Q'$. It therefore suffices to show
\begin{equation}\label{eq:curv-test}
 \mathcal R(t,y)+P Q(y)+D Q(-y)<0
\end{equation}
on the remaining interval, with $P=[H(t)]_+$ and $D=0$.

When both $A,-B$ are exceptional put $\alpha=A^2 Q(-AB)$, $\beta=B^2 Q(-AB)$. The same monotonicity and direct cubing give
\[
 0.3<0.9^2 Q(-0.9)\le\alpha,\beta\le Q(-0.9)<0.4,\qquad
 \alpha\beta=(1-g(-AB))^2<0.14 .
\]
With $L_+,L_-$ the contributions of the remaining labels in the two weight equations, we have $w_A=L_++\alpha w_{-B}$ and $w_{-B}=L_-+\beta w_A$. Thus their combined curvature contribution is bounded above by
\[
 \frac{(H(t)+\beta H(-t))L_++(H(-t)+\alpha H(t))L_-}{1-\alpha\beta}.
\]
Both $L_+$ and $L_-$ are nonnegative. If the numerator of either coefficient is negative, use zero as an upper bound for that coefficient. Otherwise we may replace the denominator by $0.86$ and maximize the affine numerator over the two endpoints $0.3,0.4$ for $\beta$ or $\alpha$. Define
\[
 \mathcal P(t)=\left\{0,\frac{100H(t)+30H(-t)}{86},
                         \frac{100H(t)+40H(-t)}{86}\right\}.
\]
Take $P=\max\mathcal P(t)$ and $D=\max\mathcal P(-t)$. With these nonnegative coefficients we can now use $L_+\le\sum w_j Q(\xi_j)$ and $L_-\le\sum w_j Q(-\xi_j)$ over the remaining labels. It suffices to verify \eqref{eq:curv-test} on $[-0.67,0.67]$. By reflection the subinterval $[-0.2,0.67]$ suffices. At least one remaining weight is positive in every case.

\subsection{Rational coefficient bounds}\label{sec:coeff}
The polynomial bounds here and in Section~\ref{sec:last} are computer-assisted. We use exact rational arithmetic throughout, with all inputs and coefficient formulas given below. If $p(l+(h-l)s)=\sum_{i=0}^n a_i s^i$, allowing zero leading coefficients, set
\begin{equation}\label{eq:bern}
 B_j(p;l,h,n)=\sum_{i=0}^j\frac{\binom ji}{\binom ni}\,a_i
   \qquad (0\le j\le n).
\end{equation}
Then $p(l+(h-l)s)=\sum_j B_j\binom nj s^j(1-s)^{n-j}$ by the binomial theorem. A positive lower bound on the $B_j$ holds on the entire interval.

For a nonzero rational $x<1$ used in the comparisons, let $q^+(x)$ be the least positive multiple of $1/1000$ greater than $Q(x)$. For $1+xq>0$, the test $q>Q(x)$ is equivalent to $x((1+xq)^3(1-x)^2-1)>0$, also for $x<0$. Check the selected multiple and its predecessor by this test. For fixed $t$ first select the nonnegative coefficients $P,D$. Only then use monotonicity on each successive interval $[a,b]$ below to bound $P Q(y)+D Q(-y)$ by $Pq^+(b)+Dq^+(-a)$. By Lemma~\ref{lem:endpoints} we need to test both $y=a$ and $y=b$. For the one-exception case it suffices to use $P=H(t)$, since the alternative $P=0$ follows from the no-exception case. For two exceptions test all pairs from $\mathcal P(t)\times\mathcal P(-t)$ except $(0,0)$ for the same reason. These tests include the maximizing pair for every $t$. No upper bound for $Q$ is multiplied by a negative candidate in the comparison step.

For each indicated endpoint $y\ne0$ put $Z=1-v^3$, $t=Z/y$ and $D_v=9v^8(1+v+v^2)^3$. Take $[l,h]$ to be the interval
\[
 [(1-0.81|y|)^{1/3},(1+0.81|y|)^{1/3}]
\]
rounded outwards to multiples of $1/1000$. The first two rows each use just one value of $y$. The last column gives strict lower bounds on all the coefficients \eqref{eq:bern} with $n=26$ for $p(v)=D_v$ times the indicated expression. All entries follow by substitution using
\[
 Q(Z)=\frac{1+v}{v^2(1+v+v^2)},\quad
 ZQ'(Z)=kv^{-5}-Q(Z),\quad ZQ''(Z)=k(k+1)v^{-8}-2Q'(Z)
\]
with cancellation at $v=1$.
\[
\begin{array}{@{}lclcr@{}}
 \toprule
 \text{Test}&y\text{ or list}&\text{Expression}&\text{Count}&\min B_j>\\
 \midrule
 H&1&H(t)-\mathcal R(t,y)&1&0.001\\
 \text{None}&0.9&-\mathcal R(t,y)&1&5\\
 \text{One}&\text{list I}&-\mathcal R(t,y)-H(t)q^+(b)&12&5\\
 \text{Two}&\text{list II}&-\mathcal R(t,y)-Pq^+(b)-Dq^+(-a)&48&8\\
 \bottomrule
\end{array}
\]
The two lists of consecutive subdivision points are
\[
 \begin{aligned}
 \mathrm{I}\quad &-0.90,\ -0.70,\ -0.50,\ -0.20,\ 0.20,\ 0.50,\ 0.72,\\
 \mathrm{II}\quad &-0.20,\ 0.20,\ 0.45,\ 0.67 .
 \end{aligned}
\]
For example, $y=-0.90$, $b=-0.70$ in list I gives $q^+(b)=0.426$, $[l,h]=[0.647,1.201]$ and the least coefficient occurs at $j=20$, between $5.07$ and $5.08$. These estimates give \eqref{eq:curv-test}. Summing with the remaining positive weights proves $F_*''<0$ and completes Lemma~\ref{lem:unit}.

\section{A coordinate of modulus greater than one}\label{sec:large}

We prove Lemma~\ref{lem:large}. Write $R=5/3$, $c_0=0.9$, $d_0=0.648$. The endpoint $a>1$ is a single label. Select the second positive label at $r$ and a most negative label at $-b$, retaining any other labels tied with either of them. Assume $m_r\le R\min(m_a,m_{-b})$.

\subsection{Comparison of three labels}
Put $X=a^2$, $z=ar$, $u=r^2=z^2/X$ and $s=ab$. Then $0<u<z<d_0$. Divide the masses by $m_r$ and write $\eta_a=m_a/m_r$, $\eta_b=m_{-b}/m_r$. In the rows for $a,r$ remove the other two selected labels. The remaining sums in \eqref{eq:single} are
\[
 E_a=\eta_a-uQ(z)-\eta_b(s^2/X)Q(-s),\qquad
 E_r=1-\eta_a XQ(z)-\eta_b(s^2/X)Q(-sz/X).
\]
For every remaining positive coordinate $y\le r$, \eqref{eq:Qbounds} gives $Q(ry)/Q(ay)\ge(1-ay)/(1-ry)\ge(1-z)/(1-u)$. For negative $y$ the ratio is greater than one. Hence $(1-z)E_a-(1-u)E_r\le0$. Equivalently,
\[
 \begin{aligned}
 \eta_a A-B_0+\eta_b(s^2/X)\Delta&\le0,\\
 A=1-z+(X-z^2)Q(z),\qquad B_0&=1-u+u(1-z)Q(z),\\
 \Delta&=(1-u)Q(-sz/X)-(1-z)Q(-s).
 \end{aligned}
\]
Since $A,\Delta>0$ and both mass ratios are at least $1/R$, we obtain
\begin{equation}\label{eq:three}
 X(A-RB_0)+s^2\Delta\le0 .
\end{equation}

Suppose $s\ge c_0$. For fixed $z$ the left side increases with $X\ge1$. Indeed, $(1-u)Q(-sz/X)$ increases and \eqref{eq:Qbounds} gives
\[
 \begin{aligned}
 (6-5z)\partial_X[X(A-RB_0)]
 &=(6-5z)\bigl(1-z-R+(2X-z^2)Q(z)\bigr)\\
 &\ge4-\tfrac83z+z^2>0 .
 \end{aligned}
\]
It also increases with $s$, since
\[
 \partial_s(s\Delta)=(1-u)g'(-sz/X)-(1-z)g'(-s)>0 .
\]
Take $X=1$, $s=c_0$ in this lower comparison. By \eqref{eq:Qbounds}, $Q(-c_0 z)\ge k/(1+3z/4)$, and $Q(-c_0)<0.387$ by cubing. The resulting lower bound is
\begin{equation}\label{eq:rowpoly}
 \begin{aligned}
 D(z)={}&(1-z)\bigl(1-Rz^2Q(z)\bigr)+(1-z^2)(Q(z)-R)\\
 &+c_0^2\left((1-z^2)\frac{k}{1+3z/4}-0.387(1-z)\right).
 \end{aligned}
\end{equation}
We verify $D(z)>0$ on $[0,d_0]$ in Section~\ref{sec:last}. This contradicts \eqref{eq:three}. Hence $ab<c_0$ and in particular $b<1$.

\subsection{The positive half of the interval}
Rescale the masses now by $m_a$, so that $m_a=1$ and $m_r\le R$. This rescales $F_*$ by a positive constant. Put
\[
 C(\theta)=1.23-0.88\theta+0.4\theta^2 .
\]
We first establish the comparison
\begin{equation}\label{eq:interpolate}
 (1-\theta)yQ'(\theta y)+C(\theta)Q(\theta y)\ge\tfrac34 Q(y)
 \qquad(-c_0\le y\le d_0,\ 0\le\theta\le d_0).
\end{equation}
Only the two endpoint values of $y$ need arithmetic checks.

Indeed, for $\gamma>0$, increasing distinct $p_i\in[0,1]$ and increasing distinct $y_j\in[-c_0,d_0]$, every square matrix with entries $(1-p_i y_j)^{-\gamma}$ has positive determinant. To prove this by induction divide each column by its first entry and subtract successive columns from right to left, replacing column $j$ by column $j$ minus column $j-1$. Expand along the first row. The remaining differences are integrals over successive intervals of
\[
 \gamma(p_i-p_1)(1-p_1 y)^{\gamma-1}(1-p_i y)^{-\gamma-1}.
\]
After extracting positive factors, multilinearity gives an integral of a smaller determinant with exponent $\gamma+1$ at ordered nodes. The order-one assertion starts the induction.

For $\gamma=k$ add a zero node at the beginning of each list, initially assuming all other nodes nonzero. Subtract the first row from the others and expand down the first column. The remaining entries are $p_i y_j Q(p_i y_j)$. The sign from moving the zero column past the negative nodes cancels the sign of $\prod y_j$. Hence the determinants for $Q(p_i y_j)$ are positive and by continuity nonnegative when a node is zero.

Take row nodes $\theta,\theta+\epsilon,1$, replace the second row by a difference quotient and let $\epsilon\downarrow0$. Divide the columns by $Q(\theta y)$. The rows are now $1,H_1,H_2$, where
\[
 H_1(y)=\frac{yQ'(\theta y)}{Q(\theta y)},\qquad
 H_2(y)=\frac{Q(y)}{Q(\theta y)} .
\]
The two-row inequality makes $H_1$ nondecreasing. Its endpoint values have opposite signs. The three-row inequality puts $H_2$ below the chord between the endpoints in the $H_1$ coordinate. After division by $Q(\theta y)$, the left side of \eqref{eq:interpolate} is affine in $H_1$. The endpoint checks in Section~\ref{sec:last} thus prove \eqref{eq:interpolate}.

For $t=a\theta\in[0,r]$ we have $\theta X\le ar<d_0$. Define
\[
 G_\xi(\theta)=g(\theta^2\xi),\quad
 J_\xi(\theta)=\xi Q(\theta\xi)-R G_\xi(\theta),\quad
 H_0(\theta)=S_*(a\theta)-R G_X(\theta).
\]
Apply \eqref{eq:interpolate} to $y=a\xi_j$ for each label other than $a$. All these arguments lie in $[-c_0,d_0]$. Multiplication by $w_j$ and summation give $3/4$ on the right by the row at $a$. Adding the term for $a$ and subtracting the reference function yields
\begin{equation}\label{eq:forcing}
 (1-\theta)H_0'+C H_0\ge (1-\theta)J_X'+C J_X+\tfrac34 ,
\end{equation}
where primes in this comparison denote $\theta$-derivatives.

Put $\nu=k+1=5/3$. This exponent comes from differentiation of the kernel, whereas $R=5/3$ bounds the mass ratio in the comparison. For $1\le\xi\le X$,
\[
 \partial_\xi J_\xi=k\bigl((1-\theta\xi)^{-\nu}
             -R\theta^2(1-\theta^2\xi)^{-\nu}\bigr)>0
\]
since $R\theta^2<1$. Its $\theta$-derivative has the sign of
\[
 \nu\xi\left(\frac{1-\theta^2\xi}{1-\theta\xi}\right)^{\nu+1}
       -2R\theta\bigl(1+(\nu-1)\theta^2\xi\bigr).
\]
The ratio in parentheses is at least $1+\theta$, and $\theta^2\xi\le d_0^2$. The tangent bound for $(1+\theta)^{\nu+1}$ gives the positive lower bound $\nu[1+(\nu-1)(1-2d_0^2)\theta]$. As $C>0$, the right side of \eqref{eq:forcing} is bounded below by the expression with $X=1$, proved strictly positive in Section~\ref{sec:last}.

The product $H_0(\theta)\exp(\int_0^\theta C(u)/(1-u)\,du)$ therefore increases strictly. At $\theta=r/a$ we have $F_*(r)=m_r\le R$, so $H_0\le0$ throughout. Equation~\eqref{eq:forcing} now gives $H_0'>0$. Since $G_X$ is positive and nondecreasing, $F_*(a\theta)=R+H_0/G_X$ has positive derivative, including at zero and $r/a$.

\subsection{The negative half}
Here primes again denote $t$-derivatives. We use the functions $B,T$ of \cite[Appendix~B, proof of Proposition~28]{LL27}, writing $\mathcal B$ for the former to distinguish it from balance. Set
\[
 \mathcal B(t)=\sum_j w_j(1-t\xi_j)^{-\nu},\qquad
 T(t)=(tg(t^2))'=(1+t^2/3)(1-t^2)^{-\nu}.
\]
Since $(tS_*(t))'=k\mathcal B(t)$, we have
\begin{equation}\label{eq:mean}
 \frac{F_*(t)}k=\frac{\int_t^0\mathcal B(u)\,du}{\int_t^0 T(u)\,du}
 \quad(-b\le t<0),\qquad F_*'(0)=\tfrac k2(\mathcal B/T)'(0).
\end{equation}
We adapt the symmetric operator of \cite[Appendix~A, (A.10)--(A.11)]{LL27} to the unequal endpoints $-b,a$. On $[-b,0]$ put $A(t)=(1-at)(1+bt)>0$ and
\[
 \mathcal L h=A h''+(\nu+1)A'h'-\nu(\nu+1)ab h .
\]
For $x\in[-b,a]$ direct differentiation gives
\[
 \mathcal L(1-tx)^{-\nu}
   =\nu(\nu+1)(x-a)(x+b)(1-tx)^{-\nu-2}\le0 ,
\]
so $\mathcal L\mathcal B\le0$. Replacing $A$ by $1-c_0t^2$ and $ab$ by $c_0$ defines $\mathcal L_0$. Substitution gives
\[
 \frac{\mathcal L_0 T}{T}
 =\frac{2t^2(171-2t^2-9t^4)}{45(1-t^2)^2(t^2+3)}\ge0 .
\]
Moreover,
\[
 \begin{aligned}
 (\mathcal L-\mathcal L_0)T={}&
 (c_0-ab)\bigl(t^2 T''+2(\nu+1)tT'+\nu(\nu+1)T\bigr)\\
 &-(a-b)\bigl(tT''+(\nu+1)T'\bigr)>0 ,
 \end{aligned}
\]
because $T>0$, $T'\le0$, $T''>0$ and $a>b$. Thus $W_1=T\mathcal B'-\mathcal B T'$ satisfies
\[
 (A^{\nu+1}W_1)'=A^\nu(T\mathcal L\mathcal B-\mathcal B\mathcal L T)<0 .
\]
Since $F_*'(0)>0$, \eqref{eq:mean} gives $W_1(0)>0$ and hence $W_1>0$ on the whole interval. The ratio $\mathcal B/T$ is strictly increasing. Its weighted mean on $[t,0]$ therefore gives
\[
 \frac{F_*'(t)}{k}
   =\frac{T(t)}{\int_t^0 T(u)\,du}
     \left(\frac{F_*(t)}{k}-\frac{\mathcal B(t)}{T(t)}\right)>0
     \qquad(-b\le t<0).
\]

\subsection{Four polynomial inequalities}\label{sec:last}
Here are the coefficient checks used above. With $Z=1-v^3$, put
\[
 \begin{aligned}
 P&=v^2(1+v+v^2),\qquad L=vP^2,\qquad D_0=1-Z^2,\\
 P_0&=P(1+3Z/4)D(Z),\\
 P_y&=L\bigl((y-Z)Q'(Z)+C(Z/y)Q(Z)-3B_y/4\bigr),\\
 A_0&=L\bigl((1-Z)Q'(Z)+C(Z)Q(Z)+3/4\bigr),\\
 K_0&=2kZ(1-Z)+C(Z)D_0,\qquad
 P_* = A_0^3 D_0^5-(RLK_0)^3 .
 \end{aligned}
\]
Here $B_{-0.9}=0.387$ and $B_{0.648}=1.553$ are strict upper bounds for $Q(y)$ at the respective endpoints by cubing. The identities $P Q(Z)=1+v$ and $3LQ'(Z)=3v^3+6v^2+4v+2$ make all the displayed tests polynomial. Formula~\eqref{eq:bern} with $n$ equal to the degree gives
\[
 \begin{array}{@{}lcccc@{}}
 \toprule
 p&n&[l,h]&\text{minimizing }j&\min B_j>\\
 \midrule
 P_0&11&[0.70,1]&0&0.005\\
 P_{-0.9}&12&[1,1.17]&12&0.16\\
 P_{0.648}&12&[0.82,1]&8&0.008\\
 P_*&66&[0.70,1]&0&0.013\\
 \bottomrule
 \end{array}
\]
The first and last intervals cover $0\le Z\le d_0$. For the middle rows take $Z=\theta y$, $0\le\theta\le d_0$, and compare the endpoint cubes. Thus $P_0>0$ proves positivity in \eqref{eq:rowpoly}, and $P_y>0$ gives both endpoints in \eqref{eq:interpolate}. Finally the right side of \eqref{eq:forcing} at $X=1$, $\theta=Z$, equals $A_0/L-RK_0 D_0^{-5/3}$. Its positivity follows by comparing cubes in $P_*$. This completes the proof of Lemma~\ref{lem:large}.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}